\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Kripke Semantics, Sahlqvist Frame Correspondences, Bisimulation Invariance, and Canonical Completeness for Modal Logic K in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{ModalLogic.lean}, namespace \texttt{ModalLogic}) of the metatheory of basic propositional modal logic \textbf{K} and its classical normal extensions (\textbf{KT}, \textbf{K4}, \textbf{KB}, \textbf{KD}, \textbf{K5}, \textbf{S4}, and \textbf{S5}). Starting from an inductive formula language equipped with an explicit bijection-based countable enumeration (\texttt{encode}/\texttt{decode} with \texttt{decode\_encode}), we machine-check: (i) Kripke frames, models, satisfaction, and frame validity; (ii) the five canonical Sahlqvist frame correspondence equivalences relating modal axioms $\mathrm{T}$, $4$, $\mathrm{B}$, $\mathrm{D}$, and $5$ to reflexivity, transitivity, symmetry, seriality, and Euclideanness; (iii) bisimulation invariance and bounded-morphism ($p$-morphism) invariance of modal satisfaction; (iv) a parametrized Hilbert calculus \texttt{Prov Ax} with local derivability \texttt{ProvFrom Ax}, the Deduction Theorem, finite-premise characterization, and soundness on the corresponding classes of Kripke frames; and (v) Lindenbaum's Lemma, the canonical model construction on maximally consistent sets, the Existence Lemma, the Truth Lemma, canonical frame properties for all five schemas, strong and weak completeness theorems for \textbf{K}, \textbf{KT}, \textbf{K4}, \textbf{KB}, \textbf{KD}, \textbf{K5}, \textbf{S4}, and \textbf{S5}, and semantic compactness. All 50 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with six core theorems entirely axiom-free).
\end{abstract}

\noindent\textbf{MSC2020:} 03B45, 03C95.\\
\textbf{Keywords:} modal logic, Kripke semantics, Sahlqvist correspondence, bisimulation invariance, Lindenbaum's lemma, canonical model, completeness, Lean~4 formalization.

\section{Introduction}
Propositional modal logic provides the canonical mathematical framework for reasoning about necessity, knowledge, transition systems, and relational structures \cite{kripke1963,chellas1980,blackburn2001}. Its classical metatheory rests on three interlocking pillars: frame correspondence theory linking modal axiom schemas to first-order conditions on accessibility relations \cite{sahlqvist1975,vanbenthem1983}, structural invariance of modal truth under bisimulations and bounded morphisms \cite{vanbenthem1983,blackburn2001}, and the Henkin--Lindenbaum canonical model method establishing soundness, completeness, and compactness for normal modal logics \cite{chagrov1997,blackburn2001}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{ModalLogic.lean}, namespace \texttt{ModalLogic}) with zero Mathlib or external package dependencies. Every definition and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and 50-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Syntax and Countable Enumeration}

\begin{definition}[Modal Formula Language]
The inductive type \texttt{Form} generates formulas $\varphi, \psi$ over countably many propositional atoms $p_n$ ($n \in \mathbb{N}$) from the primitive constructors $\mathsf{atom}(n)$, $\bot$, $\varphi \to \psi$, and $\Box \varphi$. Derived connectives are defined abbreviationally:
\[
\neg\varphi := \varphi \to \bot,\quad
\top := \bot \to \bot,\quad
\varphi \wedge \psi := \neg(\varphi \to \neg\psi),\quad
\varphi \vee \psi := \neg\varphi \to \psi,\quad
\Diamond\varphi := \neg\Box\neg\varphi.
\]
We define the five standard Sahlqvist modal axiom schemas:
\begin{align*}
\mathrm{T}(\varphi) &:= \Box\varphi \to \varphi, &
4(\varphi) &:= \Box\varphi \to \Box\Box\varphi, &
\mathrm{B}(\varphi) &:= \varphi \to \Box\Diamond\varphi, \\
\mathrm{D}(\varphi) &:= \Box\varphi \to \Diamond\varphi, &
5(\varphi) &:= \Diamond\varphi \to \Box\Diamond\varphi.
\end{align*}
\end{definition}

To keep Lindenbaum's Lemma completely elementary (without invoking Zorn's Lemma), we formalize an explicit G\"odel-style enumeration of \texttt{Form} using the positive pairing map $\mathrm{pairPos}(a, b) = (2a+1)2^b$ and its well-founded inverse $\mathrm{unpairPos} : \mathbb{N} \to \mathbb{N} \times \mathbb{N}$.

\begin{lemma}[Explicit Countability of \texttt{Form}]
Define $\mathrm{encode} : \mathrm{Form} \to \mathbb{N}$ by
\begin{align*}
\mathrm{encode}(\bot) &= 0, &
\mathrm{encode}(p_n) &= 4n+1, \\
\mathrm{encode}(\Box\varphi) &= 4\,\mathrm{encode}(\varphi)+2, &
\mathrm{encode}(\varphi \to \psi) &= 4\,\mathrm{pairPos}(\mathrm{encode}(\varphi),\mathrm{encode}(\psi))+3,
\end{align*}
and let $\mathrm{decode} : \mathbb{N} \to \mathrm{Form}$ be its structural well-founded inverse modulo~$4$. Then $\mathrm{decode}(\mathrm{encode}(\varphi)) = \varphi$ for every $\varphi \in \mathrm{Form}$ (\texttt{decode\_encode}). In particular, \texttt{encode} is injective (\texttt{encode\_injective}) and \texttt{decode} is surjective (\texttt{decode\_surjective}).
\end{lemma}
\begin{proof}
We first prove $\mathrm{unpairPos}(\mathrm{pairPos}(a,b)) = (a,b)$ by induction on $b$ and establish the termination bounds $(\mathrm{unpairPos}\,n)_1 \le n$ and $(\mathrm{unpairPos}\,n)_2 \le n$ by strong induction on $n$. Structural induction on $\varphi$ then verifies $\mathrm{decode}(\mathrm{encode}(\varphi)) = \varphi$ by case analysis on residue classes modulo~$4$.
\end{proof}

\section{Kripke Semantics and Sahlqvist Frame Correspondences}

\begin{definition}[Kripke Frames, Models, and Validity]
A \emph{Kripke frame} $F = (W, R)$ (\texttt{Frame W}) consists of a type of worlds $W : \mathsf{Type}\,u$ and a binary accessibility relation $R : W \to W \to \mathsf{Prop}$. A \emph{Kripke model} $M = (F, V)$ (\texttt{Model W}) pairs a frame $F$ with a valuation $V : \mathbb{N} \to W \to \mathsf{Prop}$. Satisfaction $M, w \models \varphi$ (\texttt{sat M w $\varphi$}) is defined recursively by:
\begin{align*}
M, w \models p_n &\iff V(n, w), &
M, w \models \bot &\iff \mathsf{False}, \\
M, w \models \varphi \to \psi &\iff (M, w \models \varphi \implies M, w \models \psi), &
M, w \models \Box\varphi &\iff \forall v,\, R(w, v) \implies M, v \models \varphi.
\end{align*}
A formula $\varphi$ is \emph{valid on a frame} $F$, written $F \models \varphi$ (\texttt{frameValid F $\varphi$}), if $\langle F, V\rangle, w \models \varphi$ for every valuation $V$ and world $w \in W$.
\end{definition}

Classical satisfaction clauses for derived connectives (\texttt{sat\_neg}, \texttt{sat\_top}, \texttt{sat\_and}, \texttt{sat\_or}, and \texttt{sat\_dia}: $M, w \models \Diamond\varphi \iff \exists v,\, R(w,v) \wedge M, v \models \varphi$) are proved directly from the definition.

\begin{theorem}[Sahlqvist Frame Correspondences \cite{sahlqvist1975,blackburn2001}]
For every Kripke frame $F = (W, R)$ over any universe $W : \mathsf{Type}\,u$, letting $p := p_0$:
\begin{enumerate}
\item $F \models \Box p \to p \iff R$ is reflexive (\texttt{correspondence\_T});
\item $F \models \Box p \to \Box\Box p \iff R$ is transitive (\texttt{correspondence\_4});
\item $F \models p \to \Box\Diamond p \iff R$ is symmetric (\texttt{correspondence\_B});
\item $F \models \Box p \to \Diamond p \iff R$ is serial (\texttt{correspondence\_D});
\item $F \models \Diamond p \to \Box\Diamond p \iff R$ is Euclidean (\texttt{correspondence\_5}).
\end{enumerate}
Moreover, $R$ is reflexive and Euclidean if and only if $R$ is an equivalence relation (\texttt{refl\_eucl\_iff\_equiv}), and each frame property implies frame validity of the full corresponding modal schema for every formula $\varphi$ (\texttt{frameValid\_axT\_of\_refl}, \texttt{frameValid\_ax4\_of\_trans}, \texttt{frameValid\_axB\_of\_symm}, \texttt{frameValid\_axD\_of\_serial}, and \texttt{frameValid\_ax5\_of\_eucl}).
\end{theorem}
\begin{proof}
The backward directions are straightforward semantic unfoldings. For the forward directions, we instantiate the universal valuation quantifier in $F \models \chi$ with a Sahlqvist minimal valuation tailored to a fixed world $w$:
\begin{itemize}
\item For $\mathrm{T}$ and $4$, set $V(k, x) \iff R(w, x)$; then $\langle F, V\rangle, w \models \Box p_0$ holds vacuously, yielding $R(w, w)$ (for $\mathrm{T}$) and $R(w, u) \wedge R(u, v) \implies R(w, v)$ (for $4$). Neither proof requires classical logic, so \texttt{correspondence\_T} and \texttt{correspondence\_4} are completely axiom-free in Lean~4.
\item For $\mathrm{B}$, set $V(k, x) \iff x = w$; then $p_0$ holds at $w$, so $R(w, u)$ gives $\Diamond p_0$ at $u$, yielding $v$ with $R(u, v)$ and $v = w$, i.e., $R(u, w)$.
\item For $\mathrm{D}$, set $V(k, x) \iff \mathsf{True}$; then $\Box p_0$ holds at $w$, so $\Diamond p_0$ yields an $R$-successor of $w$.
\item For $5$, given $R(w, u)$ and $R(w, v)$, set $V(k, x) \iff x = v$; then $\Diamond p_0$ holds at $w$, hence $\Diamond p_0$ holds at $u$, yielding $R(u, v)$. \qedhere
\end{itemize}
\end{proof}

\section{Bisimulation and Bounded-Morphism Invariance}

\begin{definition}[Bisimulation and Bounded Morphism]
Given Kripke models $M_1 = ((W_1, R_1), V_1)$ and $M_2 = ((W_2, R_2), V_2)$ across arbitrary universes $u, v$:
\begin{itemize}
\item A relation $Z : W_1 \to W_2 \to \mathsf{Prop}$ is a \emph{bisimulation} (\texttt{IsBisimulation M$_1$ M$_2$ Z}) if whenever $Z(w_1, w_2)$: (atoms) $V_1(p, w_1) \iff V_2(p, w_2)$ for all $p$; (forth) $R_1(w_1, u_1) \implies \exists u_2,\, R_2(w_2, u_2) \wedge Z(u_1, u_2)$; and (back) $R_2(w_2, u_2) \implies \exists u_1,\, R_1(w_1, u_1) \wedge Z(u_1, u_2)$.
\item A function $f : W_1 \to W_2$ is a \emph{bounded morphism} or $p$-morphism (\texttt{IsBoundedMorphism M$_1$ M$_2$ f}) if $V_1(p, w) \iff V_2(p, f(w))$, $R_1(w, u) \implies R_2(f(w), f(u))$, and $R_2(f(w), v) \implies \exists u,\, R_1(w, u) \wedge f(u) = v$.
\end{itemize}
\end{definition}

\begin{theorem}[Bisimulation and Bounded-Morphism Invariance \cite{vanbenthem1983,blackburn2001}]
\leavevmode
\begin{enumerate}
\item If $Z$ is a bisimulation between $M_1$ and $M_2$ and $Z(w_1, w_2)$, then $M_1, w_1 \models \varphi \iff M_2, w_2 \models \varphi$ for every modal formula $\varphi$ (\texttt{bisimulation\_invariance}).
\item If $f : W_1 \to W_2$ is a bounded morphism from $M_1$ to $M_2$, then $M_1, w \models \varphi \iff M_2, f(w) \models \varphi$ for every $w \in W_1$ and $\varphi \in \mathrm{Form}$ (\texttt{boundedMorphism\_preserves\_sat}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) proceeds by structural induction on $\varphi$ generalized over all bisimilar pairs $(w_1, w_2)$: the atomic, $\bot$, and $\to$ cases are immediate, and the $\Box\varphi$ case uses the back clause in the forward direction and the forth clause in the backward direction. For~(2), the graph $Z(x, y) := (f(x) = y)$ forms a bisimulation, so the result follows immediately from~(1). Both proofs are constructive and axiom-free.
\end{proof}

\section{Hilbert Proof Systems, Deduction Theorem, and Soundness}

To treat \textbf{K} and its classical normal extensions uniformly, we parametrize the Hilbert calculus by a predicate $\mathrm{Ax} : \mathrm{Form} \to \mathsf{Prop}$ of additional modal axioms.

\begin{definition}[Hilbert Calculus \texttt{Prov} and Local Derivability \texttt{ProvFrom}]
Provability $\vdash_{\mathrm{Ax}} \varphi$ (\texttt{Prov Ax $\varphi$}) is inductively generated by:
\begin{itemize}
\item classical propositional axiom schemas $\varphi \to (\psi \to \varphi)$ (\texttt{pl1}), $(\varphi \to (\psi \to \chi)) \to ((\varphi \to \psi) \to (\varphi \to \chi))$ (\texttt{pl2}), and $((\varphi \to \bot) \to \bot) \to \varphi$ (\texttt{pl3});
\item the normality distribution schema $\Box(\varphi \to \psi) \to (\Box\varphi \to \Box\psi)$ (\texttt{axK});
\item extra axioms $\mathrm{Ax}(\varphi) \implies \vdash_{\mathrm{Ax}} \varphi$ (\texttt{extra});
\item modus ponens (\texttt{mp}) and necessitation $\vdash_{\mathrm{Ax}} \varphi \implies \vdash_{\mathrm{Ax}} \Box\varphi$ (\texttt{nec}).
\end{itemize}
Local derivability $\Gamma \vdash_{\mathrm{Ax}} \varphi$ (\texttt{ProvFrom Ax $\Gamma$ $\varphi$}) is generated by theorems of \texttt{Prov Ax}, hypotheses in $\Gamma$, and modus ponens (without necessitation on open hypotheses). We instantiate $\mathrm{Ax}$ to obtain the eight standard normal logics: $\mathbf{K}$ ($\emptyset$), $\mathbf{KT}$ ($\mathrm{T}$), $\mathbf{K4}$ ($4$), $\mathbf{KB}$ ($\mathrm{B}$), $\mathbf{KD}$ ($\mathrm{D}$), $\mathbf{K5}$ ($5$), $\mathbf{S4}$ ($\mathrm{T} \cup 4$), and $\mathbf{S5}$ ($\mathrm{T} \cup 5$).
\end{definition}

We derive standard Hilbert metatheorems including identity, syllogism, ex falso quodlibet, double negation, contraposition, $\Box$-monotonicity (\texttt{prov\_box\_mono}), and distribution of $\Box$ over finite right-nested implication chains (\texttt{prov\_box\_foldr}: if $\vdash_{\mathrm{Ax}} \psi_1 \to \cdots \to \psi_k \to \chi$, then $\vdash_{\mathrm{Ax}} \Box\psi_1 \to \cdots \to \Box\psi_k \to \Box\chi$).

\begin{theorem}[Deduction Theorem and Finite-Premise Characterization]
For every axiom set $\mathrm{Ax}$, premise set $\Gamma$, and formulas $\varphi, \psi$:
\begin{enumerate}
\item $\Gamma \cup \{\varphi\} \vdash_{\mathrm{Ax}} \psi \iff \Gamma \vdash_{\mathrm{Ax}} \varphi \to \psi$ (\texttt{deduction\_theorem}, axiom-free);
\item $\Gamma \vdash_{\mathrm{Ax}} \varphi$ if and only if there exists a finite list $L = [\psi_1, \dots, \psi_k]$ of formulas in $\Gamma$ such that $\vdash_{\mathrm{Ax}} \psi_1 \to (\cdots \to (\psi_k \to \varphi)\cdots)$ (\texttt{provFrom\_iff\_list}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is proved by induction on $\Gamma \cup \{\varphi\} \vdash_{\mathrm{Ax}} \psi$ using \texttt{pl1}, \texttt{pl2}, and \texttt{prov\_imp\_refl}. For~(2), we first prove the iterated deduction equivalence $\Gamma \cup L \vdash_{\mathrm{Ax}} \varphi \iff \Gamma \vdash_{\mathrm{Ax}} \mathrm{foldr}(\to, \varphi, L)$ (\texttt{provFrom\_list\_or\_iff}) and the empty-context bridge $\emptyset \vdash_{\mathrm{Ax}} \varphi \implies \vdash_{\mathrm{Ax}} \varphi$ (\texttt{prov\_of\_provFrom\_empty}). Induction on $\Gamma \vdash_{\mathrm{Ax}} \varphi$ then concatenates finite premise lists in the \texttt{mp} step and discharges them cleanly via \texttt{provFrom\_list\_or\_iff}.
\end{proof}

\begin{theorem}[General and Specialized Soundness]
If every axiom in $\mathrm{Ax}$ is valid on a Kripke frame $F$, then every theorem of $\mathrm{Prov}\,\mathrm{Ax}$ is valid on $F$ (\texttt{soundness\_general}), and for any model $M$ on $F$ and world $w$, $\Gamma \vdash_{\mathrm{Ax}} \varphi$ and $M, w \models \Gamma$ imply $M, w \models \varphi$ (\texttt{soundness\_from\_general}). In particular, \textbf{K}, \textbf{KT}, \textbf{K4}, \textbf{KB}, \textbf{KD}, \textbf{K5}, \textbf{S4}, and \textbf{S5} are sound on the classes of all, reflexive, transitive, symmetric, serial, Euclidean, reflexive--transitive, and equivalence frames, respectively (\texttt{soundness\_K} through \texttt{soundness\_S5}).
\end{theorem}

\section{Lindenbaum's Lemma, Canonical Model, and Completeness}

Say $\Gamma$ is $\mathrm{Ax}$-\emph{consistent} (\texttt{Consistent Ax $\Gamma$}) if $\Gamma \not\vdash_{\mathrm{Ax}} \bot$, and \emph{maximally $\mathrm{Ax}$-consistent} (\texttt{MaxConsistent Ax $\Gamma$}) if it is consistent and satisfies $\Gamma(\varphi) \vee \Gamma(\neg\varphi)$ for every $\varphi$. Maximally consistent sets are deductively closed (\texttt{mcs\_deductively\_closed}), contain all theorems of \texttt{Prov Ax} (\texttt{mcs\_prov}), satisfy standard Boolean truth-table equivalences (\texttt{mcs\_not\_bot}, \texttt{mcs\_neg\_iff}, \texttt{mcs\_imp\_iff}, \texttt{mcs\_dia\_iff}), and coincide with maximal consistent sets (\texttt{maxConsistent\_iff\_maximal}).

\begin{lemma}[Lindenbaum's Lemma]
Every $\mathrm{Ax}$-consistent set $\Gamma$ extends to a maximally $\mathrm{Ax}$-consistent set $\Delta \supseteq \Gamma$ (\texttt{lindenbaum}).
\end{lemma}
\begin{proof}
Define an increasing chain $\Delta_0 = \Gamma$ and $\Delta_{n+1} = \Delta_n \cup \{\mathrm{decode}(n)\}$ if $\Delta_n \cup \{\mathrm{decode}(n)\}$ is $\mathrm{Ax}$-consistent, and $\Delta_{n+1} = \Delta_n$ otherwise (\texttt{lindenbaumStep}). Let $\Delta = \bigcup_{n \in \mathbb{N}} \Delta_n$ (\texttt{lindenbaumUnion}). Consistency of $\Delta$ follows by \texttt{provFrom\_iff\_list}: any derivation of $\bot$ from $\Delta$ uses only finitely many formulas, all lying in some $\Delta_N$ (\texttt{exists\_upper\_step}), contradicting consistency of $\Delta_N$. Maximality follows because any $\varphi$ consistent with $\Delta$ is consistent with $\Delta_{\mathrm{encode}(\varphi)}$ and hence inserted at stage $\mathrm{encode}(\varphi)+1$ by \texttt{decode\_encode}.
\end{proof}

\begin{definition}[Canonical Frame and Canonical Model]
Let $\mathrm{MCS}(\mathrm{Ax}) := \{\Gamma : \mathrm{Form} \to \mathsf{Prop} \mid \mathrm{MaxConsistent}\,\mathrm{Ax}\,\Gamma\}$ (a type in $\mathsf{Type}_0$). The \emph{canonical frame} $\mathcal{F}^{\mathrm{Ax}} = (\mathrm{MCS}(\mathrm{Ax}), R^{\mathrm{Ax}})$ (\texttt{canonicalFrame Ax}) sets
\[
R^{\mathrm{Ax}}(w, v) \iff \forall \varphi,\, \Box\varphi \in w \implies \varphi \in v.
\]
The \emph{canonical model} $\mathcal{M}^{\mathrm{Ax}} = (\mathcal{F}^{\mathrm{Ax}}, V^{\mathrm{Ax}})$ (\texttt{canonicalModel Ax}) sets $V^{\mathrm{Ax}}(p, w) \iff p \in w$.
\end{definition}

\begin{lemma}[Existence Lemma and Truth Lemma]
For every $w \in \mathrm{MCS}(\mathrm{Ax})$ and $\varphi \in \mathrm{Form}$:
\begin{enumerate}
\item If $\Box\varphi \notin w$, then there exists $v \in \mathrm{MCS}(\mathrm{Ax})$ with $R^{\mathrm{Ax}}(w, v)$ and $\varphi \notin v$ (\texttt{existence\_lemma}). Equivalently, $\Diamond\varphi \in w \iff \exists v,\, R^{\mathrm{Ax}}(w, v) \wedge \varphi \in v$ (\texttt{existence\_lemma\_dia}).
\item $\mathcal{M}^{\mathrm{Ax}}, w \models \varphi \iff \varphi \in w$ (\texttt{truth\_lemma}).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), let $w^- = \{\psi \mid \Box\psi \in w\}$ (\texttt{boxInv}). If $w^- \cup \{\neg\varphi\}$ were inconsistent, then $w^- \vdash_{\mathrm{Ax}} \varphi$, so by \texttt{provFrom\_iff\_list} there would be $\psi_1, \dots, \psi_k \in w^-$ with $\vdash_{\mathrm{Ax}} \psi_1 \to \cdots \to \psi_k \to \varphi$. Applying \texttt{prov\_box\_foldr} yields $\vdash_{\mathrm{Ax}} \Box\psi_1 \to \cdots \to \Box\psi_k \to \Box\varphi$; since each $\Box\psi_i \in w$, deductive closure gives $\Box\varphi \in w$, a contradiction. Extending $w^- \cup \{\neg\varphi\}$ via \texttt{lindenbaum} produces the required $v$. Part~(2) then follows by structural induction on $\varphi$, using~(1) in the $\Box\varphi$ step.
\end{proof}

\begin{proposition}[Canonicity of Standard Modal Schemas]
The canonical frame $\mathcal{F}^{\mathrm{Ax}}$ is: reflexive if $\mathrm{T} \subseteq \mathrm{Ax}$ (\texttt{canonicalFrame\_refl}); transitive if $4 \subseteq \mathrm{Ax}$ (\texttt{canonicalFrame\_trans}); symmetric if $\mathrm{B} \subseteq \mathrm{Ax}$ (\texttt{canonicalFrame\_symm}); serial if $\mathrm{D} \subseteq \mathrm{Ax}$ (\texttt{canonicalFrame\_serial}); Euclidean if $5 \subseteq \mathrm{Ax}$ (\texttt{canonicalFrame\_eucl}); and an equivalence relation if $\mathrm{T} \cup 5 \subseteq \mathrm{Ax}$ (\texttt{canonicalFrame\_equiv}).
\end{proposition}
\begin{proof}
Reflexivity and transitivity apply $\mathrm{T}$ and $4$ directly inside maximally consistent sets. Seriality derives $\Diamond\top \in w$ from $\Box\top \in w$ and $\mathrm{D}(\top)$, then invokes \texttt{existence\_lemma\_dia}. For symmetry, given $R^{\mathrm{Ax}}(w, u)$ and $\Box\varphi \in u$, assuming $\varphi \notin w$ gives $\neg\varphi \in w$, hence $\Box\Diamond\neg\varphi \in w$ by $\mathrm{B}(\neg\varphi)$ and $\Diamond\neg\varphi \in u$, i.e., $\Box\neg\neg\varphi \notin u$, contradicting $\Box\varphi \in u$ via \texttt{prov\_box\_mono} and double negation introduction. Euclideanness uses the same contradiction starting from $\Diamond\neg\varphi \in w$ (from $R^{\mathrm{Ax}}(w, v)$ and $\neg\varphi \in v$) and $5(\neg\varphi)$. Equivalence follows from \texttt{refl\_eucl\_iff\_equiv}.
\end{proof}

Define local semantic consequence $\Gamma \models_{\mathcal{C}} \varphi$ (\texttt{SemConseq C $\Gamma$ $\varphi$}) and class validity $\models_{\mathcal{C}} \varphi$ (\texttt{ClassValid C $\varphi$}) over a class $\mathcal{C}$ of Kripke frames on $\mathsf{Type}_0$.

\begin{theorem}[Strong Completeness, Weak Completeness, and Compactness \cite{kripke1963,chagrov1997,blackburn2001}]
\leavevmode
\begin{enumerate}
\item \emph{General completeness:} Whenever $\mathcal{F}^{\mathrm{Ax}} \in \mathcal{C}$, $\Gamma \models_{\mathcal{C}} \varphi \implies \Gamma \vdash_{\mathrm{Ax}} \varphi$ (\texttt{strong\_completeness\_general}) and $\models_{\mathcal{C}} \varphi \implies \vdash_{\mathrm{Ax}} \varphi$ (\texttt{completeness\_general}).
\item \emph{Eight canonical normal modal logics:} Strong completeness, weak completeness, and soundness-and-completeness equivalences hold for \textbf{K} (all frames), \textbf{KT} (reflexive), \textbf{K4} (transitive), \textbf{KB} (symmetric), \textbf{KD} (serial), \textbf{K5} (Euclidean), \textbf{S4} (reflexive and transitive), and \textbf{S5} (equivalence) (\texttt{strong\_completeness\_K}, \texttt{completeness\_K}--\texttt{completeness\_S5}, and \texttt{sound\_and\_complete\_K}--\texttt{sound\_and\_complete\_S5}).
\item \emph{Semantic compactness:} For any sound and canonical logic $(\mathrm{Ax}, \mathcal{C})$---in particular \textbf{K}, \textbf{S4}, and \textbf{S5}---a set of formulas $\Gamma$ is satisfiable in a model over $\mathcal{C}$ whenever every finite list $L \subseteq \Gamma$ is satisfiable in a model over $\mathcal{C}$ (\texttt{compactness\_general}, \texttt{compactness\_K}, \texttt{compactness\_S4}, \texttt{compactness\_S5}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), if $\Gamma \not\vdash_{\mathrm{Ax}} \varphi$ then $\Gamma \cup \{\neg\varphi\}$ is consistent; \texttt{lindenbaum} yields $w \in \mathrm{MCS}(\mathrm{Ax})$ with $\Gamma \subseteq w$ and $\neg\varphi \in w$, so by \texttt{truth\_lemma}, $\mathcal{M}^{\mathrm{Ax}}, w \models \Gamma$ and $\mathcal{M}^{\mathrm{Ax}}, w \not\models \varphi$, contradicting $\Gamma \models_{\mathcal{C}} \varphi$. Part~(2) instantiates~(1) with the canonical frame properties above. For~(3), if every finite subset of $\Gamma$ is $\mathcal{C}$-satisfiable, then $\Gamma$ must be $\mathrm{Ax}$-consistent (by \texttt{provFrom\_iff\_list} and \texttt{soundness\_from\_general}), so \texttt{lindenbaum} and \texttt{truth\_lemma} produce a satisfying world in $\mathcal{M}^{\mathrm{Ax}}$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{ModalLogic.lean} (1{,}316 lines, 57{,}399 bytes, 110 theorems) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} summarizes a representative subset of the 50 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Formula countability & \texttt{decode\_encode} & \texttt{propext, Classical.choice, Quot.sound} \\
Sahlqvist T (reflexivity) & \texttt{correspondence\_T} & \emph{none} \\
Sahlqvist 4 (transitivity) & \texttt{correspondence\_4} & \emph{none} \\
Sahlqvist B (symmetry) & \texttt{correspondence\_B} & \texttt{propext, Classical.choice, Quot.sound} \\
Sahlqvist D (seriality) & \texttt{correspondence\_D} & \texttt{propext, Classical.choice, Quot.sound} \\
Sahlqvist 5 (Euclideanness) & \texttt{correspondence\_5} & \texttt{propext, Classical.choice, Quot.sound} \\
Refl. + Eucl. $\Leftrightarrow$ Equiv. & \texttt{refl\_eucl\_iff\_equiv} & \emph{none} \\
Bisimulation invariance & \texttt{bisimulation\_invariance} & \emph{none} \\
Bounded morphism invariance & \texttt{boundedMorphism\_preserves\_sat} & \emph{none} \\
Deduction Theorem & \texttt{deduction\_theorem} & \emph{none} \\
Finite-premise theorem & \texttt{provFrom\_iff\_list} & \texttt{propext} \\
General soundness & \texttt{soundness\_general} & \texttt{propext, Classical.choice, Quot.sound} \\
Soundness (K--S5) & \texttt{soundness\_K} \dots \texttt{soundness\_S5} & \texttt{propext, Classical.choice, Quot.sound} \\
Lindenbaum's Lemma & \texttt{lindenbaum} & \texttt{propext, Classical.choice, Quot.sound} \\
Existence Lemma & \texttt{existence\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Truth Lemma & \texttt{truth\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
Canonical frame properties & \texttt{canonicalFrame\_refl} \dots \texttt{\_equiv} & \texttt{propext, Classical.choice, Quot.sound} \\
Strong completeness of K & \texttt{strong\_completeness\_K} & \texttt{propext, Classical.choice, Quot.sound} \\
Completeness (K--S5) & \texttt{completeness\_K} \dots \texttt{completeness\_S5} & \texttt{propext, Classical.choice, Quot.sound} \\
Sound \& complete (K--S5) & \texttt{sound\_and\_complete\_K} \dots \texttt{\_S5} & \texttt{propext, Classical.choice, Quot.sound} \\
Semantic compactness & \texttt{compactness\_K}, \texttt{\_S4}, \texttt{\_S5} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Summary of the Lean~4.37.1 kernel axiom audit of \texttt{ModalLogic.lean} (namespace \texttt{ModalLogic}; full 50-declaration log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{kripke1963}
S.~A. Kripke, ``Semantical analysis of modal logic~I: Normal modal propositional calculi,'' \emph{Z. Math. Logik Grundlag. Math.} \textbf{9} (1963), no.~5--6, 67--96.
\bibitem{sahlqvist1975}
H. Sahlqvist, ``Completeness and correspondence in the first and second order semantics for modal logic,'' in \emph{Proceedings of the Third Scandinavian Logic Symposium}, Stud. Logic Found. Math., vol.~82, North-Holland, 1975, pp.~110--143.
\bibitem{chellas1980}
B.~F. Chellas, \emph{Modal Logic: An Introduction}, Cambridge University Press, 1980.
\bibitem{vanbenthem1983}
J. van Benthem, \emph{Modal Logic and Classical Logic}, Indices: Monographs in Philosophical Logic and Formal Linguistics, vol.~3, Bibliopolis, 1983.
\bibitem{chagrov1997}
A. Chagrov and M. Zakharyaschev, \emph{Modal Logic}, Oxford Logic Guides, vol.~35, Clarendon Press, Oxford, 1997.
\bibitem{blackburn2001}
P. Blackburn, M. de Rijke, and Y. Venema, \emph{Modal Logic}, Cambridge Tracts in Theoretical Computer Science, vol.~53, Cambridge University Press, 2001.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}